\documentclass[11pt,reqno]{amsart}

\usepackage[T1]{fontenc}
\usepackage[letterpaper,margin=1.18in,includehead]{geometry}
\usepackage{lmodern,amssymb,mathtools}
\usepackage[expansion=false]{microtype}
\usepackage{tikz}
\usepackage{url}
\usepackage[unicode,hidelinks]{hyperref}
\hypersetup{pdftitle={Pallet loading on multiples of the long side},
 pdfauthor={Nazeeh Abdul-Hadi}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}

\newcommand{\fl}[1]{\left\lfloor #1\right\rfloor}
\newcommand{\ce}[1]{\left\lceil #1\right\rceil}
\newcommand{\res}[2]{\langle #1\rangle_{#2}}

\newcommand{\ind}[1]{[\,#1\,]}
\allowdisplaybreaks[2]
\newcommand{\hor}{\mathsf H}
\newcommand{\ver}{\mathsf V}
\title[Multiples of the long side]{Pallet loading on multiples of the long side}
\newcommand{\el}{\mathsf{E}}
\newcommand{\laa}{\mathsf{L}}
\author{Nazeeh Abdul-Hadi}
\date{}
\begin{document}

\begin{abstract}
Consider packing identical rectangles with parallel axes and
independent quarter turns, with the two wall lengths, the two tile
lengths and the requested count given in binary. After normalization
let the tile lengths be \(a\) and \(b=da+1\). On walls divisible
by \(b\) and at least \(ab\), the area bound misses the optimum by
at most one tile. When the area bound leaves \(b\) cells
empty, a test using both period counts is exact
on a family with both counts unbounded. In the same vacancy
regime, suppose one wall is below \(2ab\).
As we add periods \(ab\) to the other wall, the first period count
giving equality is determined to within one, or we prove equality
impossible at every length. The bounds coincide on several families.
For example, the area bound of 801 fails for tiles of sides 8 and 17
on a board of sides 221 and 493. At the next period the bound
of 1022 is attained. The proofs use a signed count of starts and
constructions with direct access to any tile in polynomial bit time.
\end{abstract}
\maketitle

\section{The height question}

Can an \(A\) by \(B\) rectangle hold \(n\) copies of a \(v\)
by \(w\) rectangle with axes parallel to its own, independent
quarter turns, arbitrary real translations and disjoint interiors?
All five inputs are positive integers given in binary. Problem 55 of
the Open Problems Project asks for the complexity of this decision
\cite{TOPP}. Even membership in NP is at issue \cite{Marenco}
since \(n\) can be exponential in the input length.

Divide all lengths by the greatest common divisor of the tile lengths
and round the walls down. This preserves feasibility. Indeed the
scaled tile sides are integers, so rounding down all lower left
coordinates preserves every separation and containment inequality.
The reverse implication follows by scaling up. Henceforth use these
normalized units and write the tile sides as \(a<b\). Take \(d,Q,R,k,l,s,t,m,e\) to be integers.
Our hypotheses are
\begin{equation}\label{main}
 a\ge2,\qquad b=da+1,\quad d\ge1,\qquad
 W=Qb,\quad H=Rb,\qquad Q,R\ge a .
\end{equation}
Write
\begin{align*}
 Q&=ka+s,\quad R=l a+t,\qquad 0\le s,t<a,\\
 st&=ma+e,\quad 0\le e<a,\qquad N=\fl{QRb/a}.
\end{align*}
A period is \(ab\). The area bound is \(N\), leaving area \(eb\).
A period added to the height can be filled with \(Qb\) tiles.
The width has the corresponding property.

\begin{theorem}\label{basic}
Under \eqref{main} the optimum is \(N-1\) or \(N\).
It is \(N\) if either
\[
 e\ge\min(m,a-s,a-t)
 \qquad\text{or}\qquad
 \max(k,l)\ge m\ \text{ and }\ de\ge m .
\]
\end{theorem}

Let
\[
 \tau=kl-\min(k,l)+1,\qquad m'=m+a-s-t .
\]
Thus \(\tau=\max\{(k-1)l+1,(l-1)k+1\}\), and
\((a-s)(a-t)=m'a+e\).

\begin{theorem}\label{folded}
Under \eqref{main} the area bound is attained if
\(d e\ge m\) and \(\tau\ge m\).
For \(e=1\), attainment implies at least one of the two conditions
\begin{equation}\label{plusminus}
 \bigl(d\ge m,\ \tau\ge m\bigr)
 \quad\text{or}\quad
 \bigl(d\ge m',\ kl+1\ge m'\bigr).
\end{equation}
Consequently if \(e=1\) and the second alternative fails,
the first is an exact test.
\end{theorem}

\begin{example}\label{square}
For \(h\ge2\) and \(\varepsilon=0,1\), set
\[
 k=l=h,\qquad m=d=h(h-1)+1+\varepsilon,\quad
 a=4(m+1),\quad s=t=2m+1 .
\]
Here \(e=1,\ m'=m+2\). The exact optimum is
\(N-\varepsilon\). For \(h=2\) the two squares have
side lengths 1911 and 3969, tile dimensions \(16\times49\)
and \(20\times81\), and optima 4658 and 9723 respectively.
Both period counts grow without bound, and taking \(h\)
to be a power of two makes them exponential in the total
input bit length.
\end{example}

For the next theorem keep the width between one and two periods.
The following quantities refer to \(k=1\), \(e=1\), \(m\ge2\)
and \(s,t\le a-2\), the case left by the first test.
Set \(u=a-t\). Define \(L_+\) to be \(m\) if \(d\ge m\)
and infinity otherwise. Define \(L_-\) to be \(u\) if \(d\ge u-1\)
and infinity otherwise.

\begin{theorem}\label{threshold}
Suppose \eqref{main} holds with \(k=1\), \(e=1\),
\(m\ge2\), and \(s,t\le a-2\). Let \(L\) be the first
positive \(l\) at which the area bound is attained, taking \(L=\infty\)
if there is none. With \(\infty+1=\infty\),
\[
 \min(L_+,L_-)\ \le L\ \le \min(L_+,L_-+1).
\]
If \(L_-<L_+\), one can replace \(L_-+1\) on the right
by \(L_-\) under the arithmetic test in
Section~\ref{construction}. For \(u=2\) this always works.
For \(u=3\) we have an exact answer in all cases.
When \(L_-=3<L_+\), it is
\[
 L=3+\ind{s=m+2\text{ and }d=2}.
\]
\end{theorem}

Thus for given \(a,d,s,t\) in Theorem~\ref{threshold} at most one
value of \(l\) can be in doubt. When it is, at most one request
\(n\) remains in doubt. The tests take polynomial bit time. For
every guaranteed positive answer, a certificate of linear bit length
can be verified in polynomial bit time, and a specified tile can be
returned in polynomial bit time. This includes all positive answers
when our bounds agree.

\begin{example}\label{start}
Take \(a=8\), \(s=t=5\), so \(m=u=3\). With \(d=2\) the two
tests of Theorem~\ref{basic} do not decide attainment at any
height. Theorem~\ref{threshold} gives \(L=4\). At \(l=3\)
the board is \(221\times493\) and the optimum is 800.
At \(l=4\) the board is \(221\times629\) and the optimum is 1022.
Changing to \(d=3\) gives \(L=3\), including the optimum
1178 on \(325\times725\).
\end{example}

\subsection*{Relation to prior work}
The classical modular bounds and large-rectangle results of
Barnes concern the same two orientations \cite{Barnes}.
The problem here is to tell whether a particular area bound is
attained at a specified height. A useful early reduction compares
the lists of lengths fitting on a line \cite{Minimum}. Related
block constructions appear in \cite{Martins}. We use the one-period
answer of \cite{Change}, where the additional allowance on each
line increases once. In our longer direction it can increase
arbitrarily many times. The general width reduction of \cite{Period}
gives a threshold for removing whole periods. Our thresholds here
can concern the first few periods, far below that bound.

\section{A count and a staircase}\label{startproof}

Use integer positions and half-open rectangles. Tiles of type
\(\hor\) have width \(b\) and height \(a\), and tiles of type
\(\ver\) have width \(a\) and height \(b\).
It suffices for the first assertion of Theorem~\ref{basic}
to use the subboard \(Q=a+s,\ R=a+t\). The extra strips
can be tiled exactly, and removing their areas subtracts an
integer from the area bound. The one-change result
\cite[Theorem 1.1(2)]{Change} applies with both thresholds \(a\).
Indeed with \(i\) long sides omitted on a line one can fit
\(di+\ind{i\ge a}\) short sides, since \(i<2a\).
The optimum on this subboard is
\[
 d(a+s)(a+t)+a+s+t+m-\ind{e<\min(m,a-s,a-t)}.
\]
This gives the first test and the interval. If \(s=0\) or \(t=0\)
the board can also be tiled in one orientation.

For the second test take \(k\ge m\) by symmetry and assume
\(m>0\). Reduce \(k\) to \(m\), reserving the excess width for
vertical tiles. In the reduced board put
\[
 D_i=\min(i d s,m b),\qquad 0\le i\le t .
\]
Thus \(D_0=0,\ D_t=mb\), since \(dst=m(b-1)+de\ge mb\).
Use the following grids for \(i=0,\ldots,t\), omitting empty ones.
Grid sizes give the numbers of columns and rows.
\[
\begin{array}{c|rr|rr}
\text{type}&x&y&\text{columns}&\text{rows}\\\hline
\ver &0&i b-1&D_i&1\\
\hor &D_i a&i b&s&d\\
\ver &D_i a+s b&i b&mb-D_i&1
\end{array}
\]
The triples have width \((ma+s)b\). At height \((i+1)b-1\)
the right vertical grid of one triple and the left vertical grid
of the next are separated by
\[
 sb-(D_{i+1}-D_i)a\ \ge\ sb-dsa=s.
\]
There is no other overlap in the height projections of successive
triples. The unused area up to height \((t+1)b-1\) is therefore
\[
 tsb-mba=eb.
\]
Above this height use horizontal tiles. The remaining height is
\((l b-d)a\), a nonnegative multiple of \(a\).
This proves Theorem~\ref{basic}.

\subsection{Returning to an earlier column}\label{reuse}
We prove the first assertion of Theorem~\ref{folded}.
By symmetry assume \(m\le (k-1)l+1\). Only \(2\le k<m\)
remains. Use the same \(D_i\) as before, but work in width
\(Qb\), keeping only \(kb\) vertical tiles per triple.
For each step \(i=0,\ldots,t\) put
\[
 j_i=\max\left(0,\ce{\frac{D_i-kb}{(k-1)b}}\right),
 \quad p_i=\min\bigl(j_i(k-1),m-k\bigr),
 \quad x_i=D_i-p_i b.
\]
Use the previous triple with \(D_i\) replaced by \(x_i\),
\(mb\) replaced by \(kb\) in the right count, and the height
\(ib\) replaced by \((i+j_i a)b\) throughout. Thus
\(0\le x_i\le kb\), \(x_0=0,\ x_t=kb\), and \(j_t\le l-1\).
Since \(D_{i+1}-D_i\le ds<b\), the number \(j_i\) increases
by at most one. Without an increase, separation and the
vacancy count at the join are as before.

When \(j_{i+1}=j_i+1\), write \(r=p_{i+1}-p_i\). We have
\(1\le r\le k-1\) and \(x_i>(k-1)b\), since the next
\(D\) crosses the capacity \(kb+p_i b\). At height
\[
 F=(i+j_i a+1)b-1
\]
the left and middle grids end, the right grid ending one
unit later. Put \(G=F+ab,\ X=(x_i-rb)a\). Use the following
five grids.
\[
\begin{array}{c|cc|cc}
\text{type}& x & y &\text{columns}&\text{rows}\\\hline
\ver&0&F&x_i-rb&a\\
\hor&X&F&s&b\\
\hor&X+sb&F&ra&b-d\\
\ver&X+sb&F+(b-d)a&rb&1\\
\ver&x_i a+sb&F+1&kb-x_i&a
\end{array}
\]
Indeed the third and fourth grids occupy width \(rab\)
and combined height \(ab+1\). Thus the first two grids
end at \(G\) and the part to their right ends at \(G+1\).
All columns are filled continuously from the indicated
ends of the preceding triple. At height \(G\) the next
left grid begins. The clearance there is
\[
 X+sb-x_{i+1}a=sb-(D_{i+1}-D_i)a .
\]
The rest of the next triple begins at \(G+1\).
This proves disjointness and leaves exactly the original
\(eb\) vacancies after summing the clearances. At the top
there are \(Q\) columns of \((l-j_t)b-d\) horizontal tiles
each. This number of rows is nonnegative.

\section{One exceptional residue}\label{gaps}

For the upper bounds assume \eqref{main}, \(e=1\),
\(m\ge2,\ s,t\le a-2\), and assume \(N\) tiles fit.
In particular \(s,t\ge3\). A vacancy is an uncovered unit cell.
Write \(X,Y\) for the counts of \(\hor,\ver\), respectively.
A sample of columns or rows consists of all those of one residue
modulo \(b\). Indices start at zero.

\begin{lemma}\label{reslemma}
After exchanging axes and tile types if necessary, all \(b\)
vacancies are on one row sample \(\rho\), one in each column sample.
\end{lemma}
\begin{proof}
Take a column sample \(i\) and row sample \(j\). Let \(Y_i\)
count vertical tiles meeting the column sample and \(X_j\)
horizontal tiles meeting the row sample. At the \(QR\)
intersections the number of vacancies is
\[
 QR-Y_i-X_j ,
\]
because a short side hits at most once and a long side hits
exactly once. These nonnegative entries sum to \(b\).
Subtracting the two maxima from \(QR\) gives a minimum of zero.
Hence in the lists of deficits from the two maxima, just one
entry is one, all others being zero. This proves the description
after a possible exchange.
\end{proof}

By reflecting in a horizontal line if necessary take \(0<\rho<b\).
Let \(y_i=\rho+ib\), \(0\le i<R\), be the exceptional rows, also
called markers. Put \(g_i\) equal to their vacancy counts and
\(T_i=\sum_{j=0}^i g_j\), with \(T_{-1}=0\).
Write \(\phi_i=y_i\bmod a\). We use \(\langle x\rangle_c\) for
the least nonnegative residue modulo \(c\).

\begin{lemma}\label{stocks}
The total \(Y\) is divisible by \(b\). The numbers of vertical
starts at \(y_i\) and \(y_i+1\) are congruent respectively to
\(B_i\) and \(-B_i\) modulo \(b\), where
\[
 B_i=\res{dT_i}{b}.
\]
Every other height has a multiple of \(b\) vertical starts.
If \(0<T_i<b\), the two batches together have at least \(b\)
starts. All their tiles meet every row from \(y_i+1\)
through \(y_i+b-1\).
\end{lemma}
\begin{proof}
At a row of vacancy count \(g\) the number of vertical tiles
is congruent to \(dg\) modulo \(b\), by the width equation and
\(ad=b-1\). In particular the sum of these numbers over an
ordinary row sample is divisible by \(b\), and it counts every
vertical tile exactly once. Subtracting consecutive row counts
gives starts minus starts \(b\) rows earlier. Summing these
differences at spacing \(b\), with zeros below the board,
gives the claimed congruences. Since \(\gcd(d,b)=1\), a
strictly intermediate total gives \(B_i\ne0\). The height
intervals then give the last assertion.
\end{proof}

In a physical column mark one event for each vertical tile,
at its start, and one for each vacancy. The phases of the
events, meaning their heights modulo \(a\), are
\(0,1,2,\ldots\) read cyclically. Indeed horizontal tiles have
height \(a\) and the other two lengths are \(1\bmod a\).
The number of events is \(t+a r_x\), \(0\le r_x\le l\), since the
height is \(Rb\) and there is at most one vacancy in this column.
Let \(G_j\) be the total number of vacancies of phase \(j\).
Summing the event counts over the columns and then at one phase
gives
\begin{equation}\label{event}
 \sum_x r_x=rb,\qquad
 r=\frac{Y}{b}-\frac{Qt-1}{a},\qquad
 G_j\equiv r+s\ind{j<t}\pmod a.
\end{equation}
For the last relation, each start of a vertical tile accounts
for \(a\) columns. Also
\begin{equation}\label{totals}
 X=b(Ql-r)+d .
\end{equation}
Write \(v=\res ra\). Taking least nonnegative representatives
in \eqref{event} and using \(\sum_j G_j=b\) gives
\begin{equation}\label{small}
 d\ge m+v-t\ind{s+v\ge a}.
\end{equation}
In particular at least two markers have vacancies. One of the
two phase ranges has nonzero residue and each has at least two
members.

\section{Counting horizontal ends}\label{ending}

We still assume all the hypotheses of Section~\ref{gaps}, in
the order giving the exceptional row sample. The main case
for this section is \(l=1\). The argument also gives a
necessary condition at greater heights.

\begin{lemma}\label{chains}
If \(l+t\le a-1\), then
\[
 kl\ \ge\ m+v+\fl{r/a}-(l+t)\ind{v+s\ge a}.
\]
\end{lemma}
\begin{proof}
Let \(F(y)\) count horizontal tiles starting at height \(y\)
and \(U(y)\) count those crossing row \(y\). Use zeros outside
the board. We have
\[
 F(y)-F(y-a)=U(y)-U(y-1).
\]
Within the board \(U(y)\) is \(s\) minus the vacancy count of
the row, modulo \(a\). Put
\(J_i=\sum_{0\le j\le i,\ j\equiv i\bmod a}g_j\) for \(i<R\),
with the empty sum zero. Summing the preceding difference in
steps of \(a\) through \(y_i-a\) gives
\begin{equation}\label{ends}
 F(y_i-a)\equiv s\ind{\phi_i=0}+J_{i-1}-J_{i-a}\pmod a .
\end{equation}
Indeed the last possible vacancy row of the same phase is
\(y_{i-a}\), and for the preceding phase it is \(y_{i-1}\).
When \(y_i<a\), we have \(i=0,\ 0<y_i<a\), so both sides vanish.

Sum \eqref{ends} along each of the \(a-1\) chains of indices
\(0\le i<R\) modulo \(a-1\). The \(J\)'s telescope. If \(I\)
is the last index of a chain, the surviving term is \(J_{I-1}\)
with \(R-a\le I-1\le R-2\). Thus it is the full \(G_{\phi_{I-1}}\).
By \eqref{event} the chain total is congruent to
\[
 r+s C,\qquad
 C=\#\{i\text{ on the chain}:\phi_i=0\}+\ind{\phi_{I-1}<t}.
\]
In fact \(C\) is zero or one. Phases decrease by one on each
chain and there are at most \(l\) steps since
\(R-1=l(a-1)+l+t-1\). After a zero, a further \(j\) steps give
\(\phi_{I-1}=a-1-j\ge t\). Across all chains the sum of the
\(C\)'s is \(l+t\). The first term counts \(l\) complete cycles
and one more zero if \(\phi_{R-1}<t\), while the terminal
phases omit exactly \(\phi_{R-1}\). Consequently
\[
 \sum_{i=0}^{R-1} F(y_i-a)\ \ge\
 (a-1)v+(l+t)s-a(l+t)\ind{v+s\ge a}.
\]

For the upper bound let \(P_j\) count horizontal starts at
heights of residue \(j\bmod b\). Sum the row widths over the
sample of residue \(j\). Each vertical tile hits this sample
once, so
\[
 \sum_{h=0}^{a-1}P_{j-h}=QR-aY/b-\ind{j=\rho}.
\]
Thus \(P_j-P_{j-a}=-\ind{j=\rho}+\ind{j=\rho+1\bmod b}\),
with indices read cyclically. Since addition of \(a\) makes
one cycle, these numbers \(P_j\) differ by at most one.
Their sum is \(X\) in \eqref{totals}. Hence the sum of
the \(F(y_i-a)\), which is at most \(P_{\rho-a}\), is
at most \(Ql-r+1\). Combining and using \(st=ma+1\)
proves the lemma.
\end{proof}

\begin{proposition}\label{firstbound}
If \(l=1\), then \(k\ge m\) and \(d\ge m\).
\end{proposition}
\begin{proof}
It suffices to show \(v+s<a\) by Lemma~\ref{chains} and
\eqref{small}. Suppose \(v+s\ge a\), so \(v\ge2\). Every
phase from \(t\) through \(a-1\) occurs at vacancies by
\eqref{event}. Call these the upper phases.

A column containing a vertical start of upper phase has \(a+t\)
events, by the column description and \(l=1\). With no vacancy
it consists entirely of vertical tiles. With one vacancy it
contains exactly \(d\) horizontal tiles, by its height. If
\(\phi_i\) is an upper phase, consider a vertical start at
\(y_i\). Each of its columns must have a vacancy later.
Indeed without a vacancy its start would be zero modulo \(b\).
If the vacancy came earlier, the distance from it to this
start would give \(1+ja\equiv0\bmod b\) for the number \(j\le d\)
of intervening horizontal tiles. Hence \(j=d\), leaving no
horizontal tile below the vacancy. This contradicts \(\rho>0\).

Now put \(Z_i=(aB_i+T_i)/b\), an integer by Lemma~\ref{stocks}.
At an upper phase we have
\[
 aB_i\le b-T_i,\qquad
 T_i>0\ \Longrightarrow\ Z_i=1,\quad T_i\equiv1\pmod a
 \ \text{ when }T_i>0 .
\]
For the inequality we used distinct columns of the simultaneous
starts. If \(\rho=b-1\), then \(\phi_0=0\) and each upper phase
has just one marker. Two consecutive upper phases with positive
vacancy counts now contradict \(G_j\equiv v\pmod a\).

Suppose instead \(0<\rho<b-1\). At an upper phase \(\phi_i\)
with \(i>0\), starts at \(y_{i-1}+1\) have this same phase.
By the reflected argument each of their columns has a vacancy
earlier. To see this directly, if the vacancy were later
the intervening horizontal tiles would again number \(d\),
leaving none above it and forcing \(\rho=b-1\). If
\(0<T_{i-1}<b\), we get
\[
 a(b-B_{i-1})\le T_{i-1},
 \qquad Z_{i-1}=a,
 \qquad T_{i-1}\equiv0\pmod a .
\]
Here \(Z_{i-1}\le a\) follows from \(B_{i-1}<b\) and
\(T_{i-1}<b\) by integrality. Thus every nonzero \(g_i\) in
an upper phase is one modulo \(a\), including the case
\(T_{i-1}=0\). Each upper phase must occur at least twice
with positive vacancy count since \(v\ge2\). There are at
most two occurrences of each phase. Take consecutive upper
phases \(t,t+1\). The first occurrence of \(t\) and the
immediately following \(t+1\) both have vacancies. The
intermediate total would have to be both one and zero
modulo \(a\), a contradiction.
\end{proof}

\section{Charging the gaps between row samples}\label{both}

This section proves necessity in Theorem~\ref{folded}. Return to
the hypotheses of Section~\ref{gaps}. We no longer require
either period count to be one. We will count horizontal ends
on a consecutive interval of markers. By reflecting if needed
we may take \(0\le\rho<b-1\) here. When \(\rho=0\) we use
\eqref{ends} only for \(i>0\), where its proof is unchanged.

\begin{lemma}\label{window}
Suppose \(l+t\le a-1\). There is an interval \([p,q]\)
of marker indices containing all indices with \(g_i\not\equiv0
\bmod a\). With \(D=q-p+1,\ J=\ce{D/(a-1)}\) it satisfies
\(J\le l\). Moreover
\begin{enumerate}
\item All \(J-1\) internal cuts after successive blocks of
\(a-1\) indices have \(0<T_i<b\), where a cut after \(i\)
lies between \(i\) and \(i+1\).
\item The sum of \(F(y_i-a)\) on the interval is at least
\[
 \begin{cases}
 (t+J-1)s &\text{if }v+s<a,\\
 (a-1-t-J)(a-s) &\text{if }v+s\ge a.
 \end{cases}
\]
\end{enumerate}
\end{lemma}
\begin{proof}
Let \(c,q\) be the first and last indices with
\(g_i\not\equiv0\bmod a\). They are distinct by \eqref{event}.
We first bound \(D_0=q-c+1\). Put \(h=\res{\rho}{a}\).

If \(h>0\), the first vacancy on the whole board has at
least as many preceding vertical tiles in its column as its
phase. If it is at marker \(i\), this gives \(i\ge\phi_i\),
hence \(i\ge a-h\). Reflecting vertically gives at least
\(h\) unused marker indices after the last vacancy since
the reflected initial phase is \(a-h\). Thus \(D_0\le R-a\).

If \(h=0\), we have \(c\ge a-1\). Otherwise \(0<T_c<b\)
and every vertical start at \(y_c+1\) has phase \(c+1\).
With no preceding vacancy in its column it would have at
least \(c+1\) preceding vertical tiles, impossible since
\(\rho+1<b\). Thus \(a(b-B_c)\le T_c\) by counting distinct
columns. As in Proposition~\ref{firstbound}, this forces
\(Z_c=a\), so \(T_c\equiv0\bmod a\), a contradiction.
Hence \(D_0\le R-a+1\).
In either case
\[
 J=\ce{\frac{D_0}{a-1}}\le l .
\]

We may need a few extra indices on the left. Put
\(z=\phi_q\), \(I=\ind{z<t}\), and extend the interval
to length
\[
 D=\max\bigl(D_0,(J-2+I)a+z+1\bigr),\qquad p=q-D+1 .
\]
The second length is at most \((J-1)a+t\le J(a-1)\).
If we extend, the new left endpoint has phase zero and we
add at most \(J+t-2<a-1\) indices, since
\(D_0\ge(J-1)(a-1)+1\). This stays on the board. For
\(h>0\) the first nonnegative index of phase zero is
\(a-h\le c\), while for \(h=0\) we have \(c\ge a-1\),
so \(p>0\) in that case. Also \(J=\ce{D/(a-1)}\), and
all the indicated internal cuts occur after indices
\(i\) with \(c\le i<q\). This proves the first assertion.

Apply \eqref{ends} on this interval, again summing by
chains of step \(a-1\). The initial terms of \(J_i\)
are zero modulo \(a\) before \(p\). For a chain ending
at index \(i\) the terminal \(J_{i-1}\) is congruent
to \(G_{\phi_{i-1}}\) since \(i-1+a>q\).
Here the terminal indices \(i\) range from \(q-a+2\)
through \(q\), using \(\phi_i=\res{\rho+i}{a}\)
also for negative indices. If a chain is empty, its putative
terminal \(J_{i-1}\) is both zero modulo \(a\) and congruent
to the indicated phase total. Thus the same congruence
holds for all \(a-1\) chain sums, including empty ones.

Each is congruent to \(v+s C\), with \(C\) counting zeros
plus the final phase indicator as in Lemma~\ref{chains}.
Since \(D\le J(a-1)\) and \(J\le l\), again \(C\) is zero
or one. The sum of the \(C\)'s is the number of phase-zero
indices in the interval plus \(t-I\). There are at most
\(J\) phase-zero indices and at least \(J-1+I\), the
latter by counting back from phase \(z\) at \(q\) and
using the choice of \(D\). If \(v+s<a\), take just the \(s\)
contributions. Otherwise at least \(a-1-t-J\) chains have
\(C=0\) and each contributes at least \(v\ge a-s\).
\end{proof}

\begin{lemma}\label{charge}
On the interval in Lemma~\ref{window},
\[
 \sum_{i=p}^q F(y_i-a) \ \le\ JQ-(J-1)a+1 .
\]
\end{lemma}
\begin{proof}
Use the \(J\) blocks there, the last possibly shorter.
Each horizontal end at a marker contributes its \(b\)
columns in its block. At an internal cut after \(i\)
also count the columns of \(B_i\) vertical tiles starting
at \(y_i\) in the block on the right, and those of
\(b-B_i\) vertical tiles starting at \(y_i+1\) in the block
on the left. These tiles exist by Lemma~\ref{stocks}.
The cut therefore contributes \(ab\) columns in total.

In any one block a physical column can be counted at most
once in the absence of an intervening vacancy. In fact, let
the block be \(j,\ldots,k_0\), of length at most \(a-1\).
The possible observations on the column, in order, are a
vertical start at \(y_{j-1}\), horizontal ends at markers
in the block, and a vertical start at \(y_{k_0}+1\), omitting
the first or last when there is no such cut. Without a
vacancy between two observations, the distance is a sum
of \(a\)'s and \(b\)'s. Between two horizontal ends, or
from the first vertical start to a horizontal end, this
sum has a positive number of \(a\)'s. It is a multiple
of \(b\), so it is at least \(ab\), too large.

For the last vertical start the distance from a horizontal
end would be one modulo \(b\), requiring at least \(b-d\)
copies of \(a\), since \((b-d)a=(a-1)b+1\).
The available distance is at most \((a-2)b+1\).
From the first vertical start one would also need a copy
of \(b\), again impossible. Thus any repetition needs a
vacancy at a marker of this block. Count a vacancy at the
height of a horizontal end as following that end. The
successive repetitions require distinct vacancies. Summing
over all blocks gives at most \(JQb+b\) observations,
including \((J-1)ab\) from the cuts. Division by \(b\)
proves the claim.
\end{proof}

Combining the lemmas, if \(v+s<a\) we obtain
\[
 ma+1+(J-1)s\le a\bigl((k-1)J+1\bigr)+Js+1 .
\]
Thus \(m\le(k-1)l+1\), and \(d\ge m\) by \eqref{small}.
If \(v+s\ge a\), then
\[
 m'a+1-(J+1)(a-s)\le a\bigl((k-1)J+1\bigr)+Js+1 ,
\]
so \(m'\le kl+1\), and \(d\ge m'\) by \eqref{small}.
This proves the desired alternative when \(l+t\le a-1\).

If \(l+t\ge a\), we already have \(m'<a-t\le l\).
Thus \(d\ge m'\) is enough for the second alternative.
Otherwise \eqref{small} forces \(m\le d<m'\), so
\(m\le l\le\tau\). Both alternatives in \eqref{plusminus}
are symmetric. The trivial cases omitted in Section~\ref{gaps}
satisfy the first alternative when \(m\le1\), and the second
when \(s=a-1\) or \(t=a-1\), since then both are \(a-1\)
and \(m'=0\). This completes the proof of Theorem~\ref{folded}.

\section{Signed transfers of phases}\label{transfers}

Assume now \(k=1\) in the order of Section~\ref{gaps}.
Thus \(W=(a+s)b<2ab\). Call the first and last markers with
vacancies \(y_c,y_f\). We have \(c<f\).

\begin{lemma}\label{batches}
For \(c\le i<f\) there are exactly \(B_i\) vertical starts
at \(y_i\) and \(b-B_i\) at \(y_i+1\). In each of the rows
strictly between \(y_i\) and \(y_{i+1}\) these tiles account
for all vertical tiles. All remaining starts occur in batches
of exactly \(b\), before \(y_c\) or at or after \(y_f\).
Writing \(P,S\) for the numbers of these batches before and
after, we have
\[
 P+f-c+S=Y/b\le R .
\]
\end{lemma}
\begin{proof}
In a full row the vertical count is divisible by \(b\).
By the width it is at most \(b\). Apply Lemma~\ref{stocks}
to the full rows between the indicated markers. There can
be no other starts strictly in these gaps, or extra batches
at their lower ends. All vertical starts still unaccounted
for have multiplicity divisible by \(b\), again at most \(b\)
by width. Finally any ordinary row sample counts every vertical
tile once.
\end{proof}

For each physical column keep a label, the number of events
already read, modulo \(a\). Read in increasing height, treating
vacancies at \(y_f\) before any batch there. Ties concern
distinct columns. Every event advances the label by one and
its phase is the label it advances. Call the batches of \(b\)
in the prefix and suffix pure. Each such batch advances a
width \(ab\) from a single phase to the next.

Just before the vacancies begin there are \(sb\) columns of
label zero and \(ab\) of label \(\res Pa\), with the two counts
added if the labels coincide. This follows by induction. At
each pure batch only one phase can supply width \(ab\).
Similarly just after the last vacancies, before the suffix,
there are \(sb\) columns of label \(t\) and \(ab\) of label
\(\res{t-S}a\). Read the pure suffix backwards to see this.

\begin{lemma}\label{motion}
There is a process with \(s\) units initially at phase zero
and finally at phase \(t\). At each marker \(i=c,\ldots,f\)
move a signed integer \(\delta_i\) from \(\phi_i\) to
\(\phi_i+1\), using phases modulo \(a\). A negative value means
a transfer in the reverse direction. The numbers at all phases
stay nonnegative, and the moves obey
\begin{gather*}
 \delta_i=Z_i-Z_{i-1},\qquad g_i\equiv\delta_i\pmod a,\\
 Z_{c-1}\in\{0,a\},\quad Z_f\in\{1,a+1\},\quad
 1\le Z_i\le a\quad(c\le i<f).
\end{gather*}
At entry, \(\res Pa\) is \(\phi_c\) for \(Z_{c-1}=a\) and
\(\phi_c+1\) for \(Z_{c-1}=0\). At exit, \(\res{t-S}a\)
is \(\phi_f+1\) for \(Z_f=1\) and \(\phi_f\) for \(Z_f=a+1\).
\end{lemma}
\begin{proof}
For the internal indices \(c\le i<f\) put
\(Z_i=(aB_i+T_i)/b\) as in the previous proof.
At marker \(i\) set \(h=\phi_i\). Read the vacancies and the
two groups of starts at \(y_i,y_i+1\), omitting both groups at
\(i=f\). At the first marker the columns of the two groups
have width \(ab\) and before reading have labels \(h\) or
\(h+1\). This remains true even if a vacancy precedes a start
in the same column. As \(s<a\), the entrance label
\(\res Pa\) must be one of these two. Similarly after the
last vacancies the columns of the preceding pair of groups
have labels \(\phi_f,\phi_f+1\), so the exit label is one
of those. This specifies the endpoints in the statement.

Immediately before marker \(i\), set aside widths
\(aB_{i-1}\) at phase \(h\) and \(a(b-B_{i-1})\) at \(h+1\),
the columns of the preceding pair of groups. For \(i=c\)
instead set aside \(ab\) at the entrance label, writing
\(B_{c-1}=b\) or \(0\) accordingly.
Immediately after the starts for \(i<f\), set aside the
columns just started, of widths \(aB_i,a(b-B_i)\)
at labels \(h+1,h+2\). These are the reservations used
at the next marker. What remains always has width \(sb\).
Measure the remainders in units of \(b\). At phase \(h\)
the change in the remaining width is
\[
 aB_{i-1}-aB_i-g_i=-b(Z_i-Z_{i-1}).
\]
The opposite change occurs at \(h+1\), including when some
columns with a vacancy supply a start one row later. There
is no change at any other phase. At \(i=f\) reserve \(ab\)
at the exit label after advancing only the vacancies. The
change at \(h\) is now
\(
 aB_{f-1}-g_f-ab\ind{Z_f=a+1}
 =-b(Z_f-Z_{f-1})
\)
because \(T_f=b\). This proves integrality and nonnegativity
of the unreserved counts, as well as their initial and final
values. Reducing \(b Z_i=aB_i+T_i\) modulo \(a\), with the
same endpoint residues, proves the congruence.
\end{proof}

\begin{proposition}\label{negative}
Under the standing hypotheses of this section, \(l\ge u=a-t\)
and \(d\ge u-1\).
\end{proposition}
\begin{proof}
Follow the \(s\) units of Lemma~\ref{motion} individually.
At each step simply choose the stated number from the source
phase. Lift each path to the integers starting at zero. The
total displacement is
\[
 D=Z_f-Z_{c-1}\le a+1 < st .
\]
Every final position is \(t\) modulo \(a\), so at least one
path ends at or below \(t-a\). Its first visits to
\(-1,-2,\ldots,-u\) use negative moves at phases
\(a-1,a-2,\ldots,t\), in this order. Call their indices
\(i_1,\ldots,i_u\). Each negative step costs
\(g_i\ge a+\delta_i\), since \(|\delta_i|\le s<a\).
At other steps \(g_i\ge\delta_i\). Therefore
\[
 da+1=\sum_i g_i\ \ge\ D+au\ \ge\ 1-a+au.
\]

Successive selected indices are at least \(a-1\) apart.
At the ends we have
\[
 P+i_1-c\ge a-1,\qquad S+f-i_u\ge a-1 .
\]
Indeed the left side of the first inequality is congruent
to \(a-1\) or zero modulo \(a\) by the entrance rule. In
the zero-residue alternative, equality to zero would force a
negative first move from \(Z_{c-1}=0\). Similarly the second
left side is congruent to \(a-1\) or zero. Equality to zero
would require a negative last move to \(Z_f=a+1\). Thus
\[
 l a+t=R\ \ge\ (u+1)(a-1)=u a+t-1,
\]
using Lemma~\ref{batches} and \(u=a-t\). This proves the claim.
\end{proof}

In the order of Theorem~\ref{threshold}, if the exceptional
sample consists of rows, Proposition~\ref{negative} gives
\(l\ge L_-\). If it consists of columns, exchange axes
and apply Proposition~\ref{firstbound} to get \(l\ge L_+\).
The argument starts with an unrestricted packing in either
case.

\section{A barrier with three backward moves}\label{barrier}

We now prove the exceptional negative answer in
Theorem~\ref{threshold}.

\begin{proposition}\label{threeout}
If \(g\ge2\), let
\[
 a=3g+2,\quad b=2a+1,\quad s=2g+1,\quad
 t=a-3,\quad k=1,\quad l=3 .
\]
Then \(N\) tiles do not fit.
\end{proposition}
\begin{proof}
Here \(st=(2g-1)a+1\) and \(m=2g-1\). An exceptional
column sample is impossible by Proposition~\ref{firstbound}
after exchanging axes, since \(d=2<m\). We work with an
exceptional row sample. Put \(M=2g\), so \(s=M+1\).

\subsection*{The timing of the moves}
In the proof of Proposition~\ref{negative}, equality must
hold in \(da+1\ge D+au\ge1-a+au\), since \(u=3\).
Thus \(Z_{c-1}=a,\ Z_f=1\). There are exactly three negative
steps and at each the vacancy count is \(a+\delta_i\).
All other steps have \(g_i=\delta_i\). The first and last
steps are negative. In fact \(g_c,g_f>0\), and the endpoint
values forbid a positive move at either end. Thus the three
negative steps are at phases \(a-1,a-2,t\).
Their index spacings are exactly \(a-1\), and \(P=S=a-1\).
Indeed the two end inequalities in Proposition~\ref{negative}
now have left sides congruent to \(a-1\). Any enlargement
of a spacing or an end term costs at least \(a\), with only
one unit of slack in \(R\).

The net forward transfers on the edges \(0,\ldots,t-1\)
of the phase cycle are all one, and those on the last three
edges are \(-M\). To see this, conservation at phases other
than \(0,t\) makes each of the two lists constant, the
difference is \(s\), and the sum is \(1-a\).
Hence each negative move transfers at least \(M\) units.
The first cannot transfer all \(s\). That would leave
no unit able to move before the second negative step,
since the intervening phases are \(0,\ldots,a-3\).
The second negative step would then give
\(Z_i\le a-s-M\le0\). So the first transfers \(M\).

Before the second negative step only the remaining unit
can move forward. Write \(q\) for its number of advances
there. We have \(q\le M<t\), since the value of \(Z\)
cannot exceed \(a\). Thus it does not reach an edge of
negative net transfer. The second step transfers exactly
\(M\), and \(a-2M+q\ge1\), so \(q>0\). Between the
second and third negative steps the available phases are
\(a-1,0,\ldots,t-1\). The \(M\) units now at \(t+1\)
cannot advance, so the third negative step transfers \(M\)
as well. The remaining unit must make exactly \(t-q\)
further advances.

\subsection*{The physical meaning of a transfer}
Between successive markers in the active range, all
\(b\) vertical tiles of the gap persist throughout its
\(b-1\) rows. Call the tiles starting at the lower marker
early and those starting one row later late. Each row
in the gap also meets exactly \(s\) horizontal tiles.
Every horizontal tile there carries its start phase.
Indeed on a column outside the vertical tiles the event
label in Lemma~\ref{motion} is constant throughout the gap
and equals this phase. Consequently in every row of each
gap between the first and second negative steps, \(M\)
horizontal tiles have phase \(a-1\) and one has its
current phase from \(0\) to \(q\). The \(M\) horizontal
intervals of phase \(a-1\) occupy a fixed set of columns
\(A\) throughout these gaps and the intervening markers.
For the second part of the argument the corresponding
fixed set \(A'\) has phase \(a-2\), and the single other
tile has phase from \(q\) to \(t\).

Here are details justifying the fixed sets. Within a gap
the complement of the vertical intervals is fixed. Each
component is tiled in every row by intervals of length
\(b\), uniquely from its left endpoint. A phase remains
fixed on each such interval because there are no events
there. At a marker of phase \(h\), a horizontal tile
whose phase is neither \(h\) nor \(h+1\) crosses the
marker and the adjacent rows, since its start and end
are both of its own phase. The intervening marker phases
listed above exclude the two possible changes of the
asserted fixed sets. At the middle negative step the one
horizontal tile of phase \(q\) crosses on a fixed interval
\(J\), since \(1\le q<t\). To see its phase on both sides,
one can read its actual start phase in each adjacent gap.
At the first negative marker the new \(M\) tiles of phase
\(a-1\) start there. At the second negative marker
the \(M\) tiles on \(A\) end one row later and the \(M\)
on \(A'\) begin at that marker. To justify the latter
start statements, note that a tile seen on the row
immediately above a marker of its own phase starts at the
marker, since \(a>1\). The analogous assertion just below
a marker of phase one less gives the end statements.

\subsection*{The side on which late tiles occur}
Put \(n_0=2M+1\). The first negative marker has \(a-M\)
vacancies. Immediately above it the gap has \(n_0\) late
vertical tiles, since \(B_c=2(a-M)=b-n_0\).
They all lie in one component of the horizontal complement
of \(A\). Indeed the vertical tiles in the marker row
itself are exactly the early tiles. No previous pure batch
can reach it. Such a batch would have to end just after
the marker to avoid the next full row, hence start at
\(y_c-b+1\) of phase \(a-1\). The last pure batch starts at
phase \(a-2\), as follows by the prefix induction in
Lemma~\ref{motion}. In a component compare the marker
row to the next row. The early intervals cancel, so
\[
 a\,z=b\,h+v_0 ,
\]
where \(z\) counts late tiles there, \(h\) is the decrease
in the horizontal count and \(v_0\) counts vacancies there.
All intervals being compared lie inside components since
\(A\) is present in both rows. Thus \(h\ge0\) since
\(v_0<b\), and the sum of the \(h\)'s is \(M\).
For \(h>0\) the component needs at least \(a-h\) vacancies
by reduction modulo \(a\). Two such components would
require at least \(2a-M>a-M\). Components with \(h=0\)
have \(z=0\), proving the assertion.

In any gap the component containing the single extra
horizontal interval is determined by the component lengths
modulo \(a\), since \(b\equiv1\bmod a\) and the vertical
tiles have width \(a\). Thus this interval stays within
one fixed component up to the second negative marker.
Across an intervening marker, a component with no
horizontal tile in either adjacent gap also has none on
the marker row, since \(a>1\). It has the same late count
on both sides of the marker. In detail, if \(z,z'\)
are its late counts and \(p\) is its constant total
vertical count in a gap, then the marker row contains
the \(z\) old late tiles and \(p-z'\) new early ones.
Hence its vacancies number \(a(z'-z)\), which is less
than \(a\). The global late count decreases by \(d=2\)
per forward move and never changes at a zero move, by
Lemma~\ref{stocks} and the transfer equation for \(Z_i\).
Since \(q>0\), the single interval must be in the
component containing the original \(n_0\) late tiles.

\subsection*{The second move}
Immediately below the second negative marker the early
intervals contain \(A'\), since \(J\), \(A\) and the
old late intervals all cover the marker row.
In each connected component of the union of these early
intervals compare its tiling by vertical widths on the
lower row with its content on the marker row. On the
marker row the old late tiles, \(A\) and \(J\) are unchanged,
and the remaining occupied intervals are the new early
ones and \(A'\). The same reduction modulo \(a\) shows
that all \(M\) intervals of \(A'\) lie in one component
of old early intervals, of length at least
\[
 a\ce{Mb/a}=a n_0.
\]
In the reverse comparison, all \(M\) intervals of \(A\)
lie in a single component of new late intervals. Indeed
on the upper row the intervals of \(A'\), \(J\) and
the new early intervals are unchanged, and only \(A\),
the old late tiles and the vacancies remain to be covered.
Again the total vacancy count \(a-M\) allows just one
component with a positive number of intervals of \(A\).

It follows that the spans of \(A\) and \(A'\) are disjoint.
Also \(A\) and \(A'\) must be on the same side of \(J\).
Count horizontal tiles on either side of the fixed \(J\)
in the two full rows. The counts are congruent modulo
\(a\) and at most \(M<a\). The preceding component
arguments put each whole set on one side. Reflect
horizontally if necessary so \(J\) lies to their right.

In fact \(A'\) is to the right of \(A\). In the first
gap, all \(n_0\) late tiles were in the component of
\(J\), hence to the right of \(A\). The total length
available for vertical tiles to the left of \(A\)
was at most \(a(b-n_0)<a n_0\), since \(2n_0>b\)
for \(g\ge2\). This side cannot contain \(A'\).

At the second marker at least \(n_0\) new late intervals
must therefore be to the left of \(A'\), by the component
containing \(A\). The total late count has just risen
from \(n_0-2q\) by \(n_0\), by the value of \(Z\)
and \(g_i=a-M\). Thus at most \(n_0-2q\) late tiles
are available in the component of \(J\) to the right of
\(A'\). As before, this is the only component that can
lose late tiles on the way to the third negative step.
It would have to lose \(2(t-q)\), which would give
\(2t\le n_0\). But \(2t=6g-2>4g+1=n_0\) for
\(g\ge2\), a contradiction.
\end{proof}

\section{Realizing the backward moves}\label{construction}

We give a construction for \(k=1,\ e=1\) when \(u\le m\) and
\(d\ge u-1\). The case \(u>m\) needs no new construction in
Theorem~\ref{threshold} since then \(L_+\le L_-\). Throughout,
\(s,t\le a-2\), \(u=a-t\ge2\). Put
\[
 M=m+1,\quad w=s-M,\quad n_0=dM+1,\quad
 \epsilon=d-u+1 .
\]
We have \(0\le w\le u-2\), since \(su=(w+1)a-1\) and
\(s\le a-2\). The identities
\begin{equation}\label{identities}
 uM=(w+1)t+u-1,\qquad
 u n_0+\epsilon=b+dwt
\end{equation}
follow from \(st=ma+1\).

\subsection{Rows between markers}
We first specify a convenient way of describing a packing. Markers
are now chosen by us, at heights \(Y_i\) a distance \(b\) apart.
In a gap consisting of the \(b-1\) rows strictly between successive
markers, use \(b\) vertical tiles spanning every row of the gap.
The symbol \(\el\) means such a tile starting at \(Y_i\), and
\(\laa\) means one starting at \(Y_i+1\).
The remaining \(sb\) units of width are occupied by horizontal
tiles. We group their columns into three blocks \(A,C,D\).
In this section \(A\) denotes the block of \(M\) columns moving
backwards in phase, and \(C,D\) denote the two other blocks.
Their widths in columns sum to \(s\). A block of zero columns
may be omitted. Within each block all horizontal tiles start
at a common phase, in the sense of their bottom coordinates
modulo \(a\). The order of symbols gives the order from left
to right in a gap, with no horizontal space between them.
Exponents denote repetitions. The symbols \(\el,\laa\) have
width \(a\), while a horizontal block of \(p\) columns has
width \(pb\).

\begin{lemma}\label{rows}
At a marker of phase \(h\), the following replacements and
their horizontal reflections are valid. Blocks outside the
replacement are unchanged. Here \(F\) is a horizontal block
of \(p\) columns.
\begin{enumerate}
\item At phase \(h\) a block may exchange places with any run of
\(\el\)'s. At phase \(h+1\) it may exchange places with any run of
\(\laa\)'s. Neither exchange has vacancies.
\item If \(F\) has phase \(h\), the replacement
\[
 F\el^c\laa^{dp}\ \longrightarrow\ \el^{c+dp}F
\]
advances its phase by one and leaves \(p\) vacancies.
\item If \(F\) has phase \(h+1\) and \(n'\ge dp+1\), the replacement
\[
 \el^{c+n'} F\ \longrightarrow\ F\el^c\laa^{n'}
\]
reduces its phase by one and leaves \(n'a-pb\) vacancies.
\end{enumerate}
Here \(c\) is any nonnegative integer. A replacement can be
followed at the same marker by a free rearrangement of tiles
beginning at \(Y_i+1\). A free rearrangement of intervals ending
at \(Y_i\) can precede a replacement when they are filled from
that height.
\end{lemma}
\begin{proof}
The only row to check is the marker row. At height \(Y_i\)
all incoming \(\el\)'s and blocks of phase \(h\) end, while the
incoming \(\laa\)'s and blocks of phase \(h+1\) end at
\(Y_i+1\). The outgoing intervals start at the corresponding
heights. A horizontal block of another phase continues without
change. In the second replacement the incoming late run occupies
the right end of the marker row. The new early run is on the
left. The clearance is \(pb-dpa=p\). In the third replacement
the incoming \(F\) occupies the right end, while the outgoing
\(F\) and the \(c\) early tiles start on the left. The clearance
is \(n'a-pb\). In a free rearrangement the intervals in question
have a common end and restart height. These local checks give
actual tilings of the horizontal columns between consecutive
changes, since each restart and the next end of that block have
the same phase and the intervening length is a multiple of
\(a\). Distinct markers are \(b>a\) apart.
\end{proof}

\subsection{The arithmetic test}
Call the right and left sides 0 and 1, and give their horizontal
blocks sizes \(w_0=\ce{w/2}\), \(w_1=\fl{w/2}\). There are \(u\)
backward moves, indexed \(0,\ldots,u-1\). Move \(j\) supplies
\[
 d_j=n_0+\epsilon\ind{j=0}
\]
new late positions on side \(j\bmod2\).
For \(r=0,1\) and \(0\le j\le u\), let
\begin{align*}
 q_r(j)&=\sum_{\substack{0\le i<j\\i\equiv r\bmod 2}}d_i, &
 p_r(j)&=\min\left(t,\fl{\frac{q_r(j)}{d w_r}}\right),\\
 b_r(j)&=q_r(j)-d w_r p_r(j),&
 c_r(j)&=d w_r(t-p_r(j)).
\end{align*}
Set \(p_r(j)=0\) if \(w_r=0\). The sum is a count of indices
times \(n_0\), with one possible addition of \(\epsilon\).
The test allowing one fewer period is
\begin{equation}\label{shorttest}
 c_{1-r}(u-2)=0,\qquad r=(u-2)\bmod 2 .
\end{equation}
Write \(\eta=0\) if it holds and \(\eta=1\) otherwise.

\begin{lemma}\label{stockroom}
For \(0\le j\le u-2\) we have
\[
 b_0(j)+b_1(j)+d_j\le b .
\]
At \(j=u-2\), with \(r=j\bmod2\), put
\[
 v=b-b_0(j)-b_1(j)-d_j,\qquad y=c_r(j),\qquad z=c_{1-r}(j).
\]
Then \(v+y+z=n_0\).
\end{lemma}
\begin{proof}
For \(j=0\) we need \(dM+1+\epsilon\le b\), which follows
from \(a-M\ge2,\ \epsilon\le d\). Consider \(j\ge1\).
A side with positive \(c_r(j)\) has \(b_r(j)<d w_r\).
If both have positive \(c_r(j)\), use \(dw\le b-n_0\).
If both have zero \(c_r(j)\), use
\[
 b-b_0(j)-b_1(j)=(u-j)n_0-c_0(j)-c_1(j)
\]
from \eqref{identities}. If only side \(r\) has positive
\(c_r(j)\), let \(h\) be the number of earlier moves on
the other side. We have
\[
 b_0(j)+b_1(j)
 \le h n_0+\epsilon -d(w-w_r)t+d w_r .
\]
It suffices that \(d w_r(t+1)\le (u-1-h)n_0\).
For \(r=0\) we have \(u-1-h\ge\ce{u/2}\), and for \(r=1\)
we have \(u-1-h\ge\fl{u/2}\). In either case
\[
 (u-1-h)(w+1)\ge u w_r
\]
by \(w+1\le u\). Apply \(uM\ge(w+1)(t+1)\).
The last identity in the lemma follows by summing the amounts
supplied, including \(d_j\) and the remaining \(n_0\),
in \eqref{identities}. It also holds at \(u=2\).
\end{proof}

\begin{proposition}\label{waves}
Under the assumptions of this section, the area bound is
attained at \(l=u+\eta\).
\end{proposition}
\begin{proof}
Use markers
\[
 Y_i=(a-1+i)b,\qquad 0\le i\le I=(u-1)(a-1)+\eta a .
\]
The backward moves are at indices \(j(a-1)\) except that
the last one is at \(I\). The corresponding phases are
\(a-1,a-2,\ldots,t\). Before the first marker the order of
the columns is
\[
 C\el^b A D,
\]
with \(C,D\) of sizes \(w_1,w_0\) respectively, all horizontal
phases zero. Fill the vertical part with \(a-1\) rows of \(b\)
tiles starting at multiples of \(b\). The initial horizontal
columns run from zero to \(Y_0+1\), a multiple of \(a\).

\subsection*{Alternating moves}
For each \(j\) with \(0\le j\le u-2\) use local coordinates
reflected horizontally for odd \(j\). Let \(r=j\bmod 2\).
In these coordinates call the right block \(D\), of size \(w_r\),
and the left one \(C\), of size \(w_{1-r}\). Put
\(p=p_r(j)\), \(h=b_r(j)\), \(h'=b_{1-r}(j)\),
\(v=b-h-h'-d_j\). The incoming word is
\[
 \laa^{h'} C\el^{v+d_j} A D\laa^h .
\]
The two forward phases are the \(p_i(j)\) on their respective
sides (ignore empty blocks). The phase of \(A\) is \(-j\).
Lemma~\ref{stockroom} gives \(v\ge0\). Unless \(j=u-2\)
and \(\eta=1\), use part (3) of Lemma~\ref{rows}, obtaining
\[
 \laa^{h'} C A\el^v\laa^{d_j}D\laa^h .
\]
Count marker offsets from this move. At offset \(j+p\)
the marker phase is \(p-1\), so shift \(D\) left over the
\(d_j\) late positions by part (1). If the offset is zero,
do this when the late tiles start at the first move. Now
advance \(D\) at offsets \(j+p+1,\ldots,j+p_r(j+1)\),
each time moving it to the right by part (2). The total
number of positions needed is
\[
 \lambda=d w_r(p_r(j+1)-p)\le h+d_j.
\]
At unused markers continue unchanged. All offsets are
at most \(j+t\le a-2\). Thus before the next backward
move we have
\[
 \laa^{h'} C A\el^{v+\lambda}D\laa^{h+d_j-\lambda}.
\]
On reflecting this is the required next word, since
\(h+d_j-\lambda=b_r(j+1)\). This argument remains valid
when a forward block is empty, with a zero shift of phase
and adjacent runs of the same kind combined.

If \(\eta=0\), at the penultimate backward move
\(j=u-2\) we have \(z=0\) in Lemma~\ref{stockroom}.
Hence \(y\le n_0\) and the last forward advances on that
side all fit, giving \(\lambda=y\). All nonempty forward
blocks have now reached \(t\), and \(v+\lambda=n_0\).
The last backward move replaces \(A\el^{n_0}\) by
\(\laa^{n_0} A\). This is the reflection of part (3).
There are no early positions left.

\subsection*{One extra circuit}
Suppose \(\eta=1\). At \(j=u-2\), keep the local names above
and use \(y,z\) as in Lemma~\ref{stockroom}, so \(z>0\).
Here \(u\ge3\), since \(u=2\) implies \(w=0\).
Now \(d_j=n_0\). Move \(A\) left over just the last \(n_0\)
early positions, leaving the first \(v\) undisturbed. This gives
\[
 \laa^{h'} C\el^v A\laa^{n_0}D\laa^h .
\]
At offset \(j+p\) leave \(z\) late positions between \(A\)
and \(D\) when shifting \(D\) left. Complete the forward
moves of \(D\) as above, using \(y\) late positions. They
fit since \(y+z\le n_0\). At the marker of phase \(t\) at
offset \(a-1\), the word and its next two changes are
\begin{align*}
 &\laa^{h'} C\el^v A\laa^z\el^y D\laa^{h+v}\\
 {}\longrightarrow{}&
 \laa^{h'} C\el^v\laa^z A\el^y D\laa^{h+v}\\
 {}\longrightarrow{}&
 \laa^{h'} C\el^v\laa^z\el^y A D\laa^{h+v}.
\end{align*}
Indeed \(A\) has phase \(t+1\). It shifts across the late
run at this marker and the early run at the next one.

Measure new offsets from that marker of phase \(t\).
For \(p'=p_{1-r}(j)\), advance \(C\) from offset \(u+p'\)
through \(a-1\), one phase at every marker. The first
advance uses part (2) with \(c=v\), the others with \(c=0\).
These moves consume exactly \(z\) positions, leaving
\[
 \laa^{h'}\el^{v+z} C\el^y A D\laa^{h+v}.
\]
At offset \(a\) the phase is again \(t\). Both forward
blocks are finished. Shift \(C\) to the left across the
\(v+z\) early positions, using the common end at the marker.
All \(v+z+y=n_0\) early positions together can now be used
for the last backward move to the left. To check the
simultaneous replacement directly, its incoming substring
\(\el^{v+z} C\el^y A\) becomes \(C A\laa^{n_0}\).
On the marker row the incoming \(A\) and the outgoing
\(C A\) leave \(n_0 a-Mb\) vacancies. On both sides of the
marker the filled widths agree.

\subsection*{Ends and area}
In either case all horizontal blocks now have phase \(t\).
From \(Y_I+1\) use \(a-1\) rows of vertical tiles in the
late positions. The horizontal columns finish at the same
height
\[
 H_0=Y_I+1+(a-1)b=Rb-(b-1).
\]
This is of phase \(t\). Put \(d\) full horizontal rows
on top. The only vacancies occur at markers. The backward
moves leave \((u n_0+\epsilon)a-uMb\) in all. The forward
moves leave \(wt\). By \eqref{identities} their sum is
\(b\). This proves attainment.
\end{proof}

\begin{example}\label{pulse}
For the \(221\times629\) pallet in Example~\ref{start},
\(M=4,\ w_0=1,\ w_1=0,\ n_0=9,\ \epsilon=0\).
The first supply of nine late positions permits four forward
moves, each using two. At the penultimate backward move
\(v=7,\ y=0,\ z=2\). The extra circuit allows this last
pair of positions to be used on the other side.
Figure~\ref{fig:wave} shows the resulting packing.
\end{example}

\begin{figure}[tbp]
\centering
\definecolor{tileblue}{RGB}{197,222,229}
\definecolor{tilegold}{RGB}{245,212,151}
\begin{tikzpicture}[x=.56pt,y=.56pt]
\fill[black] (0,0) rectangle (629,221);
\foreach \X/\Y/\tw/\th/\cols/\rows/\shade in {
0/0/17/8/7/17/blue,
0/136/8/17/15/5/gold,
119/0/8/17/15/4/gold,
119/68/17/8/7/8/blue,
120/132/8/17/2/1/gold,
120/149/17/8/1/9/blue,
136/132/17/8/6/2/blue,
137/148/8/17/2/1/gold,
137/165/17/8/1/7/blue,
153/148/17/8/19/2/blue,
154/164/8/17/2/1/gold,
154/181/17/8/1/5/blue,
170/164/17/8/18/2/blue,
171/180/8/17/2/1/gold,
171/197/17/8/1/3/blue,
187/180/17/8/17/2/blue,
188/196/8/17/36/1/gold,
188/213/17/8/25/1/blue,
238/72/8/17/15/4/gold,
238/140/17/8/14/1/blue,
239/0/17/8/7/9/blue,
358/0/17/8/15/7/blue,
358/56/8/17/17/4/gold,
358/124/17/8/7/2/blue,
476/141/17/8/1/9/blue,
477/124/8/17/2/1/gold,
493/128/8/17/15/5/gold,
494/56/17/8/7/9/blue,
613/0/8/17/2/13/gold} {
  \begin{scope}[shift={(\X,\Y)}]
  \pgfmathtruncatemacro{\W}{\tw*\cols}
  \pgfmathtruncatemacro{\Hh}{\th*\rows}
  \filldraw[fill=tile\shade,draw=black,line width=.17pt]
    (0,0) rectangle (\W,\Hh);
  \ifnum\cols>1
    \pgfmathtruncatemacro{\limX}{\cols-1}
    \foreach \i in {1,...,\limX}
      \draw[black,line width=.13pt] ({\tw*\i},0)--({\tw*\i},\Hh);
  \fi
  \ifnum\rows>1
    \pgfmathtruncatemacro{\limY}{\rows-1}
    \foreach \i in {1,...,\limY}
      \draw[black,line width=.13pt] (0,{\th*\i})--(\W,{\th*\i});
  \fi
  \end{scope}
}
\draw[line width=.45pt] (0,0) rectangle (629,221);
\foreach \x in {0,119,238,357,493,629}
  \draw[line width=.4pt] (\x,0)--(\x,-8)
   node[below,inner sep=1pt]{\scriptsize \(\x\)};
\end{tikzpicture}
\caption{An optimal packing of 1022 tiles of sides 8 and 17,
shown with the height axis running to the right. The three
backward moves occur at 119, 238 and 493. The extra circuit
runs from 357 to 493. The two final horizontal rows appear
at the far right.}
\label{fig:wave}
\end{figure}

\subsection{Three moves with a different initial row}\label{threemoves}
It remains to handle the shorter height for \(u=3\) when
\eqref{shorttest} fails. Here \(su=(w+1)a-1\) implies
\(w=0\) or 1. The former satisfies the test. In the latter,
\(a=3g+2,\ s=2g+1,\ m=2g-1\), with \(g\ge2\).
Proposition~\ref{threeout} covers \(d=2\).

\begin{proposition}\label{threein}
In the latter case, if \(d\ge3\), then \(l=3\) suffices.
\end{proposition}
\begin{proof}
This time give \(A\) size \(m\) and \(C,D\) one column
each. Put
\[
 n'=dm+1,\qquad p=m+1,\qquad
 Y_i=(i+1)b-1\quad (0\le i\le3(a-1)).
\]
The backward moves are at \(a-1,2(a-1),3(a-1)\).
The initial order is \(C\laa^{b-pd}A D\laa^{pd}\), with
all tiles starting at zero. The vertical tiles reach height
\(Y_0+1=b\). Apply part (2) of Lemma~\ref{rows} to advance
\(D\) at \(i=0,\ldots,p-1\). This gives
\[
 C\laa^{b-pd} A\el^{pd}D .
\]
Move \(A\) right by the reflected part (3), using
\(pd=n'+d-1\). At the same marker \(C\) can shift across
the late positions, giving
\[
 \laa^{b-pd+n'}C\el^{d-1} A D .
\]
Advance \(C\) to the left on the next \(t\) markers,
using \(td\) late positions. With \(z=b-pd+n'-td=2d+2\)
and \(v=td+d-1-n'\), the second backward move gives
\[
 \laa^z C A\el^v\laa^{n'}D .
\]
Indeed \(v=dg-2\ge0\). At offset \(p+1\) after that
move the marker phase is \(p-1\). Shift \(D\) across the
\(n'\) late positions. From offset \(p+2\) to \(t+1=a-2\)
advance it a further \(t-p\) times. It uses
\(d(t-p)=d(g-1)\le n'\). The early run after \(A\) now
has length
\[
 v+d(t-p)=n'+d-3.
\]
Use that whole run for the final backward move to the
right. The nonnegative clearances at the three backward
moves are \(a-m,\ a-m,\ a-m+(d-3)a\).
Together with the \(2t\) forward vacancies they sum to
\(b\). The last horizontal phase is \(t\). The suffix
has \(a-1\) rows of vertical tiles from \(Y_{3(a-1)}+1\)
and all columns end at \(Rb\), as required.
\end{proof}

\section{Decision and verification}\label{access}

The upper and lower bounds now give Theorem~\ref{threshold}.
If no finite threshold is supplied by the two necessary tests,
attainment is impossible. The positive staircase attains
\(L_+\) when finite. For \(L_-<L_+\) we have \(u\le m\),
and Proposition~\ref{waves} gives \(u+\eta\).
For \(u=3\) the two propositions concerning three backward
moves give the stated distinction. Additional full periods
are tiled by ordinary grids.

\subsection*{Using further periods}
For \(k,l\) both greater than one the constructions still
apply to a smaller board with full periods removed, with
corresponding additions to the count. For example one can
set \(k=1\), apply the construction in Section~\ref{construction},
and fill \((k-1)ab\) of remaining width with vertical tiles.
In the setting of Section~\ref{gaps}, if \(l+t\le a-1\), the
row direction is impossible unless
\begin{equation}\label{or}
 (d\ge m,\ (k-1)l+1\ge m)
 \qquad\text{or}\qquad
 (d\ge m',\ kl+1\ge m').
\end{equation}
This is the conclusion of Section~\ref{both} before allowing
an exchange of the axes. Without the size condition retain
\eqref{small}, which requires \(d\ge\min(m,m')\). If both orders are excluded the optimum is \(N-1\).
For general \(e\) one can also use the classical lower bound
\(\min(st,(a-s)(a-t))\) on the unused area by subdividing
tiles into bars of length \(a\) \cite{Barnes}. Here we used
\(W\equiv s,\ H\equiv t\bmod a\).

\subsection*{What the verifier reads}
Use a tag for the construction and a constant number of
integers recording the reduced dimensions, the order of the
axes and the period counts. Recompute the reduction, divisions
and tests from the five original numbers, checking the format
and the choice of construction and comparing its count with
the requested \(n\). A fixed tie rule allows comparison to a
recomputed canonical record. The one-period construction uses
the corresponding record of \cite{Change}, which also has a
constant number of integer fields. A request below the
constructed count uses a prefix in the order given below.
These checks take polynomial bit time with a record of \(O(B_0)\)
bits for total input bit length \(B_0\). In particular every
sum \(q_r(j)\) in Section~\ref{construction} uses at most one
division by two, multiplication and addition. All parameters,
products and indices have \(O(B_0)\) bits.

Containment, separation and count were proved for every
accepted construction, giving soundness. Where the lower
and upper bounds agree, every feasible request has an accepted
record by the corresponding construction and restriction to
a prefix. Completeness here means existence of one such layout.
A given packing need not have this form. Failure of the
constructions at an unexcluded count is inconclusive.

\subsection*{Tile access}
Use the indexed part first, followed by the filled strips
above and on the right. Ordinary grids use division with
remainder, and the one-period part uses the access algorithm
of \cite{Change}. In the staircase of Section~\ref{startproof}
each triple has \(mb+sd\) tiles.
For Section~\ref{reuse}, take all the triples first, of
\(kb+sd\) tiles each. Read the returns afterwards.
Their number is \(\ce{(m-k)/(k-1)}\).
For the return numbered \(j\) starting at zero, put
\(p=j(k-1)\). It follows the triple of index
\[
 i=\fl{\frac{(k+p)b}{ds}}
\]
because it occurs when \(D_i\) would next exceed
\((k+p)b\), which is strictly below \(mb\).
Its five grids together give \(Qb+r\) tiles with
\(r=\min(k-1,m-k-p)\). This follows by summing the table,
or by noting that the area is \(Qb\cdot ab+rab\).
Only the last return can have smaller \(r\), so division
by \(Qb+k-1\) suffices to find the return containing a
given index.
For the two constructions of Section~\ref{construction}
take first the vertical tiles. Each gap contributes a group
of \(b\), with the prefix and suffix in groups of the same
size. Locate a group by division. In the gap word sum the
widths of all preceding runs to locate the desired vertical
tile, using \(Y_i\) or \(Y_i+1\) as specified. Each word is
computed with a constant number of operations. The quotient
on dividing the marker index by \(a-1\) locates the backward
move, except that the optional extra circuit is handled
explicitly. Forward advances within a run are counted by
clipping the offset to its range of active markers.

Take the horizontal blocks in fixed order. Use \(H_0\)
as in Proposition~\ref{waves}, and set \(H_0=Rb\) in
Proposition~\ref{threein}. In each column of a backward
block there are \((H_0+u)/a\) entries, and in each forward
column \((H_0-t)/a\). Indeed the successive bottom heights
increase by \(a\) apart from one extra unit at a forward
move and one unit less at a backward move. No tile index is
lost when columns change position, as the block always
has the same width. Use increasing row index within each
block, then increasing column within a row.

For a zero-based row index \(h\), let the signed shift be
the number of forward moves of its block so far, or minus
the number of backward moves. At marker \(Y_i\), using
the shift \(D\) just before the marker, the number of
starts strictly below the marker in one column of the block is
\[
 \ce{\frac{Y_i-D}{a}}.
\]
This follows from the preceding spacing rule, including
an end at the marker itself and a backward move where the
old block ends one unit later. Binary search finds the last
marker with this count at most \(h\). Use the state after
that marker, or the initial state if none, for the horizontal
position and shift \(D'\). The bottom is \(ha+D'\).
Thus access takes polynomial bit time without expanding
the words or their repetitions. Finally undo the exchange
of axes and multiply coordinates by the original common
divisor.

\section{Scope}

The Lean 4 proofs verify the one-tile interval in
Theorem~\ref{basic} and the staircase with and without
returns, including the optima 1178 in Example~\ref{start}
and 4658 in Example~\ref{square}. The equivalences use
the original real-coordinate packing predicate, in a
specified order of the axes, with arithmetic hypotheses
on the reduced quantities and positive height residue
for the staircase. The arguments involving exceptional
rows, the exclusion for three backward moves, the other
constructions and the bit complexity bounds are written proofs.

Theorem~\ref{threshold} does not require a bound on \(l\)
or on the number of changes in the line capacities of the
longer wall. A question remains at \(l=u\) when both direct
tests fail to give an exact answer. For \(e>1\) there can
be exceptional samples on both axes. A collection of
several start counts need not have the order used in
Lemma~\ref{motion}. These results do not establish NP
membership for general pallet loading.

\end{document}